\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{booktabs}
\usepackage[affil-it]{authblk}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{
  pdftitle={A counterexample to the weak (1,1) conjecture for Stein's rough maximal operator},
  pdfauthor={Zhenyu Sun}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\doi}[1]{\mbox{\textsc{doi}\,\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Sph}{\mathbb{S}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\av}{\mathcal{A}}
\newcommand{\D}{\mathcal{D}}
\newcommand{\ent}{\mathcal{H}}
\newcommand{\eps}{\varepsilon}
\newcommand{\wt}{\mathrm{w}}
\newcommand{\rest}{\mathrm{rw}}

\title{A counterexample to the weak $(1,1)$ conjecture\\ for Stein's rough maximal operator}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We give a negative answer to Stein's question on weak type $(1,1)$ for rough maximal operators. In every dimension $n\ge2$ we construct a nonnegative integrable angular kernel for which the weak estimate fails on indicators. For the same kernel and a single nonnegative $f\in L^1(\R^n)$, the averages have infinite upper limit almost everywhere as the radius tends to zero. The kernel is even and nonincreasing in the angular distance from a fixed axis.

At each scale we average over dyadic rectangles of the same length and different widths. We construct a density supported where two sequences of trials record their first success at the same finite step. When the times differ, we choose a common scale that leaves one trial undecided. Iteration yields large averages on most of the square. For a fixed finite probability vector, we vary the apertures of nested pairs of antipodal caps and mix their normalized indicators with the given weights. The supremum of the weak type constant is comparable, up to dimensional factors, to one plus the Shannon entropy of the weights.
\end{abstract}

\tableofcontents

\section{Introduction}

Let $\sigma$ denote surface area on $\Sph^{n-1}$, where $n\ge2$. For a nonnegative $\Omega\in L^1(\Sph^{n-1},d\sigma)$, consider the averages and maximal operator
\begin{equation}\label{def}
  \av^\Omega_r f(z)=\frac1{r^n}\int_{|w|<r}\Omega(w/|w|)\,|f(z-w)|\,dw,\qquad
  M_\Omega f(z)=\sup_{r>0}\av^\Omega_r f(z)\,.
\end{equation}
Approximating each radius from below shows that the supremum over positive rational radii suffices. Polar coordinates give
\begin{equation*}
  M_\Omega f(z)\le\int_{\Sph^{n-1}}\Omega(\theta)
  \sup_{r>0}\frac1r\int_0^r |f(z-t\theta)|\,dt\,d\sigma(\theta)\,.
\end{equation*}
For $1<p\le\infty$, the one-dimensional maximal theorem and Minkowski's inequality give an $L^p$ bound~\cite[Theorem~10]{gs}. This argument takes the supremum separately in each direction. Stein~\cite[Ch.~II, \S5.19, p.~83]{stein} asked whether integrability of $\Omega$ alone implies weak type $(1,1)$. We answer this question in the negative.

\paragraph{The counterexample.}
Write $\theta=(\theta_1,\theta_\perp)$ and let $d(\theta)=\arccos|\theta_1|$ be the angular distance to the nearer of the two poles $\pm e_1$. We call $\Omega$ \emph{axially decreasing} if $\Omega(\theta)=\phi(d(\theta))$ almost everywhere for some nonincreasing $\phi:(0,\pi/2]\to[0,\infty)$. Such a kernel is even up to a null set. The values at the poles are immaterial. All logarithms are natural unless otherwise indicated.

\begin{theorem}\label{main}
For every $n\ge2$ there is a nonnegative axially decreasing kernel $\Omega$ with $\int_{\Sph^{n-1}}\Omega\,d\sigma=1$ for which
\begin{equation*}
  \sup_{\substack{0<|E|<\infty\\t>0}}
  \frac{t\,|\{z:M_\Omega\ind_E(z)>t\}|}{|E|}=\infty\,.
\end{equation*}
For this kernel there is a single nonnegative function $f\in L^1(\R^n)$ such that
\begin{equation}\label{div}
  \limsup_{r\downarrow0}\av^\Omega_r f(z)=\infty
  \qquad\text{for almost every }z\in\R^n\,.
\end{equation}
The same kernel satisfies
\begin{equation*}
  \int_{\Sph^{n-1}}\Omega\,[\log\log(e^e+\Omega)]^\gamma\,d\sigma<\infty
  \qquad\text{for every }0\le\gamma<1\,.
\end{equation*}
\end{theorem}

For axially decreasing kernels the power $\gamma=1$ suffices for weak type $(1,1)$. Section~\ref{orlicz} proves this by comparing the kernel on successive angular annuli.

\paragraph{Earlier estimates.}
Stein records two sufficient conditions in~\cite[Ch.~II, \S5.19]{stein}. The first, due to R.~Fefferman~\cite{fefferman}, is domination by a sum of normalized indicators of geodesic balls with coefficients $c_j>0$ satisfying $\sum_j c_j(1+\log^+(1/c_j))<\infty$. The second, due to Christ and Rubio de Francia~\cite{cr}, is $\Omega\in L\log^+L$. For a planar result under monotonicity and an additional hypothesis, see Hudson~\cite{hudson} and the discussion in~\cite[p.~1]{cj}. Chen and Ji~\cite[Theorem~1.5]{cj} proved a weak type bound for the sum of $L\log^+L$ and a Hausdorff--Choquet space. The question for general integrable kernels appears also in~\cite[Question~8]{gs} and~\cite[Question~1.1]{cj}.

\paragraph{Entropy of the weights.}
Fefferman's condition suggests asking how large the weak type constant can be if the coefficients are fixed and only the caps can vary. We restrict the caps to a single nested family. For each integer $s\ge0$ set
\begin{equation}\label{caps}
  C_s=\{\theta\in\Sph^{n-1}:|\theta_\perp|\le4\sqrt{n-1}\,2^{-3s}|\theta_1|\},
  \qquad U_s=\frac{\ind_{C_s}}{\sigma(C_s)}\,.
\end{equation}
Thus $C_s$ is a pair of antipodal caps. For a finite or countable probability vector $p=(p_i)$ with positive entries, let $\ent(p)=\sum_i p_i\log(1/p_i)$.

Write $\|g\|_{1,\infty}=\sup_{t>0}t\,|\{|g|>t\}|$. For an operator $T$ let $\|T\|_{\wt}$ be the best constant in $\|Tf\|_{1,\infty}\le C\|f\|_1$ and $\|T\|_{\rest}$ the best constant when $f$ ranges over indicators of sets of finite measure.

\begin{theorem}\label{entropy}
For every finite probability vector $p=(p_1,\ldots,p_N)$ with positive entries,
\begin{equation}\label{entropybound}
  1+\ent(p)\lesssim_n
  \sup_{(s_i)}\|M_{\sum_i p_iU_{s_i}}\|_{\rest}
  \le\sup_{(s_i)}\|M_{\sum_i p_iU_{s_i}}\|_{\wt}
  \lesssim_n 1+\ent(p)\,,
\end{equation}
where both suprema run over pairwise distinct nonnegative integers $s_1,\ldots,s_N$. If $p$ is a countably infinite probability vector with $\ent(p)=\infty$, there exist pairwise distinct nonnegative integers $s_i$ for which $M_{\sum_i p_iU_{s_i}}$ fails restricted weak type $(1,1)$.
\end{theorem}

For equal weights the supremum has order $1+\log N$. In both lower bounds the apertures are chosen after the weights have been specified. For each kernel in~\eqref{def} the two weak type constants in fact agree by Moon's theorem in the form of Sj\"olin and Soria~\cite[Theorem~10]{ss}. We recall the argument in Section~\ref{weights}. Our lower bounds exhibit the indicators directly.

\paragraph{How the common radius enters.}
The main difficulty in a lower bound is that all directions in~\eqref{def} share one radius. In the dyadic model of Section~\ref{dyadic}, fixing that radius amounts to fixing the length of a rectangle, while the cap determines its width. To obtain a large weighted sum at one length, we arrange two sequences of trials in the binary digits of the coordinates. The density vanishes unless both sequences first succeed at the same finite step. At a point where the times differ, a suitable rectangle reveals one success but leaves the other trial at that time undecided. The resulting conditional average compensates for the weight of the selected part of the sum. In one of the two cases the remaining part also contributes its full weight. These contributions accumulate under iteration.

Section~\ref{transfer} transfers the equal-weight construction to spherical caps and proves Theorem~\ref{main}. In Section~\ref{weights} we vary the success probabilities at each split to prove Theorem~\ref{entropy}. Section~\ref{rays} gives the corresponding entropy estimate for a finite family of planar rays.

\section{Dyadic rectangles at a common scale}\label{dyadic}

We will compare an average over a pair of narrow antipodal caps with an average over a long, thin rectangle. Its length is determined by the radius and its eccentricity by the aperture of the cap. We first construct large averages in a dyadic model in which all the rectangles have the same length at each step.

On the unit square $[0,1)^2$ with Lebesgue probability, let $X$ and~$Y$ be the two sequences of binary digits, numbered from~$1$. The digits are independent and fair. We use terminating expansions at dyadic rationals.

For nonnegative integers $i,j$, let $P_{i,j}F$ be the conditional expectation of~$F$ given the first $i$ digits of~$X$ and the first $j$ digits of~$Y$. We take its value to be the average over the half-open dyadic rectangle of side lengths $2^{-i},2^{-j}$ containing the point.

For a positive integer $h$, a finite construction of width~$h$ consists of a nonempty finite set $K$ of positive integers, a nonempty finite set $S$ of nonnegative integer shifts, positive weights $(p_s)_{s\in S}$ summing to one, and a nonnegative function~$F$. We require $k+s\le h$ for every $k\in K$ and $s\in S$. The function $F$ depends only on the first $h$ digits of each coordinate and has uniform marginals,
\begin{equation}\label{marg}
  \E(F\mid X)=\E(F\mid Y)=1\,.
\end{equation}
In particular, $F$ has integral one. Our aim is to make
\begin{equation}\label{D}
  \D F=\max_{k\in K}\sum_{s\in S}p_s P_{k,k+s}F
\end{equation}
large on most of the square while keeping $F$ a normalized indicator $\ind_E/|E|$. All the shifts in~\eqref{D} must use the same~$k$. We start with $h=1$, $K=\{1\}$, $S=\{0\}$ and $F=1$.

\subsection{Combining two constructions}

Suppose two constructions, denoted by $L$ and~$R$, are given relative weights $\alpha,\beta>0$ with $\alpha+\beta=1$. We want to retain the large averages from one of them despite the weight attached to it. To do so we introduce two sequences of trials. The new density is supported where the first successes in the two sequences occur at the same finite time. When one sequence succeeds first, we choose a common length so that the rectangles for one group of shifts reveal this success but leave the corresponding trial in the other sequence undecided. The conditional probability of a tie can then be much larger than its unconditional probability.

\paragraph{Allocation of digits.}
Increase the smaller width to the larger one, denoted by~$h$, by ignoring extra digits. For positive integers $b,D$ set
\begin{equation}\label{layout}
  d_m=Db+(m-1)(h+b),\qquad a=Db+D(h+b),\qquad H=a+h+1\,.
\end{equation}
The new width is $4H$. We write $(d,d+h]$ for digit positions $d+1,\ldots,d+h$. In the first $Db$ positions of $X$ we place a mask $A=(A_1,\ldots,A_D)$ of $D$ consecutive words of length~$b$. After each of $D$ gaps of length~$h$ we place a trial word $X_m^0$ of length~$b$. We use the same arrangement in~$Y$, translated by~$H$, for a mask $B$ and trial words $Y_m^0$. The gaps allow us to insert copies of the two given constructions, one of each for every $1\le m\le D$.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
 & Positions in $X$ & Positions in $Y$\\
\midrule
Masks $A,B$ & $(0,Db]$ & $(H,H+Db]$\\
Trial words $X_m^0,Y_m^0$ & $(d_m+h,d_m+h+b]$ & $(H+d_m+h,H+d_m+h+b]$\\
Copy $(L,m)$ & $(d_m,d_m+h]$ & $(2H+d_m,2H+d_m+h]$\\
Copy $(R,m)$ & $(H+d_m,H+d_m+h]$ & $(H+d_m,H+d_m+h]$\\
\bottomrule
\end{tabular}
\end{center}

Within each coordinate all the listed blocks are disjoint, since $d_D+h+b=a<H$. Each copy uses the local numbering $1,\ldots,h$ in its two blocks. Write $F_{L,m}$ and $F_{R,m}$ for the corresponding densities. No digit among the first $H$ positions of $Y$ enters the construction.

\paragraph{First successes.}
Choose $u,v\in(0,1)$ such that $2^bu$ and $2^bv$ are integers. The $m$th trial in~$X$ succeeds when $X_m^0\oplus B_m$ belongs to a fixed set of $2^bu$ words, where $\oplus$ denotes bitwise addition modulo two. For the trial in~$Y$ use $Y_m^0\oplus A_m$ and a fixed set of $2^bv$ words. The masks ensure that even after either coordinate has been fixed, the two sequences still consist of independent trials with their original success probabilities.

Let $I$ and~$J$ be the first success times in~$X$ and~$Y$, respectively, with value $\infty$ if there is no success. Write
\begin{equation}\label{c}
  \rho=(1-u)(1-v),\qquad
  \pi=\PP(I=J<\infty)=\frac{uv(1-\rho^D)}{1-\rho},\qquad
  c=\pi^{-1}\,.
\end{equation}
We use the density
\begin{equation}\label{density}
  F=c\sum_{m=1}^D\ind_{\{I=J=m\}} F_{L,m}F_{R,m}\,.
\end{equation}

\begin{lemma}\label{marglemma}
The function in~\eqref{density} satisfies~\eqref{marg} and has integral one. If both original densities are normalized indicators, then so is~$F$.
\end{lemma}

\begin{proof}
Fix all the digits of~$X$. The words $X_m^0\oplus B_m$ are uniform because the words $B_m$ are uniform. The same holds for $Y_m^0\oplus A_m$ by uniformity of the words $Y_m^0$. These two families and the $Y$-blocks of all the copies are mutually independent. By the marginal condition for each copy, the conditional expectation of the $m$th summand before multiplication by~$c$ is $uv\rho^{m-1}$. Their sum is~$\pi$. Fixing $Y$ instead leaves the words $X_m^0,A_m$ and the $X$-blocks of all copies independent and uniform, so the other marginal is also one.

The events $\{I=J=m\}$ are disjoint. If the two original densities have respective nonzero values $a_L,a_R$, the only nonzero value of~$F$ is $ca_La_R$. Its integral is one by either marginal identity.
\end{proof}

\subsection{Conditional averages and the choice of scale}

The two coordinates of a left copy are offset by $2H$, whereas those of a right copy are aligned. We therefore take
\begin{equation}\label{shifts}
  S=(2H+S_L)\cup S_R,\qquad
  K=\bigcup_{m=1}^D\bigl((d_m+K_L)\cup(H+d_m+K_R)\bigr)\,.
\end{equation}
The weights are $p_{2H+s}=\alpha p_s^L$ for $s\in S_L$ and $p_s=\beta p_s^R$ for $s\in S_R$. The two sets of shifts are disjoint, and neither depends on the trial index~$m$. Since $k\le H+a$ and $s\le 2H+h$ for all $k\in K$ and $s\in S$, we have $k+s\le 4H-1$.

Write $P^{L,m},P^{R,m}$ for conditional averages in the local coordinates of the copies. The next identities specify which trials are still undecided on a given dyadic rectangle.

\begin{lemma}\label{prefix}
On $\{J=m,\ I\ge m\}$, for $k=d_m+t$ with $t\in K_L$, one has
\begin{align}
  P_{k,k+2H+s}F&=cu\,P^{L,m}_{t,t+s}F_{L,m} &&(s\in S_L)\,,\label{eqL}\\
  P_{k,k+s}F&=1 &&(s\in S_R)\,.\label{eqoff}
\end{align}
On $\{I=m,\ J\ge m\}$, for $k=H+d_m+t$ with $t\in K_R$, one has
\begin{equation}\label{eqR}
  P_{k,k+s}F=cv\,P^{R,m}_{t,t+s}F_{R,m}\qquad(s\in S_R)\,.
\end{equation}
\end{lemma}

\begin{proof}
For~\eqref{eqL}, the $X$-prefix ends in the gap just before the $m$th trial word. It contains $A$ and precisely the first $m-1$ trial words of~$X$. The $Y$-prefix extends beyond $H+a$, so it contains $B$ and all the trial words of~$Y$. Thus the event $\{J=m,\ I\ge m\}$ is determined by the two prefixes. On every such rectangle the only possible finite tie is at~$m$. Since $X_m^0$ is still uniform, this tie has conditional probability~$u$.

The rectangle fixes exactly $t$ and $t+s$ digits of the left copy, since $t+s\le h$. It fixes no $X$-digit of the right copy, whose conditional mean is therefore one by~\eqref{marg}. The unread digits of the two copies and the trial word $X_m^0$ are independent, proving~\eqref{eqL}.

For~\eqref{eqoff}, $k+s\le a+h<H$. The $Y$-prefix is independent of $(F,X)$, so the conditional average equals $\E(F\mid X_1,\ldots,X_k)=1$ everywhere.

For~\eqref{eqR}, the $X$-prefix contains $A$ and all the trial words of~$X$. The $Y$-prefix contains $B$ and ends in the gap before $Y_m^0$, since $t+s\le h$. The event $\{I=m,\ J\ge m\}$ is therefore determined, and the remaining probability of a tie is~$v$. No $Y$-digit of the left copy is visible, since $H+a<2H$. Its conditional mean is one, while the right copy has precisely the prescribed prefixes of lengths $t,t+s$. Independence gives~\eqref{eqR}.
\end{proof}

Write $\D_L,\D_R$ for the operators of the two original constructions, acting on the indicated copies. Summing at a fixed $k$ and then maximizing over the corresponding $t$ gives
\begin{equation}\label{gain}
  \begin{aligned}
    J=m<I&\quad\Longrightarrow\quad \D F\ge\beta+\alpha cu\,\D_L F_{L,m}\,,\\
    I=m<J&\quad\Longrightarrow\quad \D F\ge\beta cv\,\D_R F_{R,m}\,.
  \end{aligned}
\end{equation}
In the first line every right shift contributes its full weight by~\eqref{eqoff}. In the second we discard the left shifts by positivity. The strict comparisons in~\eqref{gain} are used only to choose among averages already computed on fixed rectangles. Conditioning on a strict comparison would rule out a tie altogether.

\subsection{Equal weights}

When $u=v$ is small and both constructions have weight $1/2$, each multiplier in~\eqref{gain} is close to one for sufficiently many trials. A left choice also adds $1/2$. Iterating the construction produces a gain proportional to the number of left choices. We keep track of the width because it controls the smallest cap used in the counterexample.

\begin{proposition}\label{balanced}
For every integer $\ell\ge2$ there is a construction with $2^\ell$ equal weights, width $h_\ell$ satisfying $\log h_\ell\le C\ell\log(\ell+1)$, and a normalized indicator $F_\ell$ such that
\begin{equation}\label{probability}
  \PP\{\D F_\ell\ge\ell/16\}
  \ge 1-\frac{2\ell}{(\ell+1)^3}-\frac4\ell\,.
\end{equation}
\end{proposition}

\begin{proof}
Fix $\ell$ and use the same parameters at every step,
\begin{equation*}
  b=\lceil3\log_2(\ell+1)\rceil,\quad q=2^{-b},\quad
  D=q^{-2},\quad u=v=q,\quad \alpha=\beta=1/2\,.
\end{equation*}
Take the zero word as the sole successful word in each masked trial. Starting from the initial construction, combine two copies of the preceding construction $\ell$ times. By~\eqref{c} the two multipliers in~\eqref{gain} are both
\begin{equation}\label{factor}
  g=\frac{cq}{2}=\frac{1-q/2}{1-(1-q)^{2D}}\ge 1-q/2\,.
\end{equation}

We follow a path from the root, choosing copy $(L,m)$ if $J=m<I$ and copy $(R,m)$ if $I=m<J$. A tie, including $I=J=\infty$, ends the path in failure. Its probability at one step is
\begin{equation*}
  \tau=\pi+(1-q)^{2D}\le\frac{q}{2-q}+e^{-2/q}\le 2q\,.
\end{equation*}
All probabilities here are under Lebesgue measure. The choice of a copy depends only on the masks and trial words at the current vertex. Conditional on this choice the copy retains its original distribution. By symmetry and induction, each prescribed word of $\ell$ left and right choices occurs without failure with probability $((1-\tau)/2)^\ell$. Hence failure has probability at most $\ell\tau$, and conditional on no failure the number $B$ of left choices has the binomial distribution with parameters $\ell,1/2$.

On a complete path, iterating~\eqref{gain} yields
\begin{equation*}
  \D F_\ell\ge g^\ell+\frac12\sum_{j=0}^{\ell-1}g^j
  \ind_{\{\text{choice }j+1\text{ is left}\}}\ge B/4\,,
\end{equation*}
since $g^j\ge1-\ell q/2\ge1/2$ for $0\le j\le\ell$ by~\eqref{factor}. Chebyshev's inequality bounds the conditional probability of $B<\ell/4$ by $4/\ell$. Adding the failure probability gives~\eqref{probability}.

By~\eqref{layout}, $4H\le CD(b+1)h$ at each step. Thus $\log h_\ell\le\ell\log(CD(b+1))\lesssim\ell\log(\ell+1)$. Lemma~\ref{marglemma} preserves the normalized indicator at every step. Its nonzero value after $\ell$ steps is $c^{2^\ell-1}$, since each step squares the previous value and multiplies it by~$c$.
\end{proof}

\section{From rectangles to spherical caps}\label{transfer}

A rectangle containing the observation point need not lie in a narrow cone with vertex at that point. We leave two binary digits unused after every selected digit of the first coordinate. This ensures that either end quarter of the rectangle carries exactly a quarter of its mass. The more distant quarter lies in the required cone.

\subsection{A common radius for all the caps}

We allow two translations in the indices. The first makes the radii small, and the second lets us place a whole family of cap pairs inside any prescribed pair of antipodal caps about the same axis.

\begin{lemma}\label{lift}
Given a finite construction as in Section~\ref{dyadic} and integers $A,B\ge0$, put
\begin{equation*}
  R_k=2^{-3(k+A)},\qquad \Omega_{p,B}=\sum_{s\in S}p_s U_{s+B}\,.
\end{equation*}
There are independent uniform binary sequences $X(z),Y(z)$ on $[0,1)^n$ such that the function $G(z)=F(X(z),Y(z))$, extended by zero off the cube, satisfies
\begin{equation}\label{physical}
  \max_{k\in K}\av^{\Omega_{p,B}}_{2\sqrt n\,R_k}G(z)
  \ge c_n\,\D F(X(z),Y(z))
\end{equation}
for almost every $z$ in the cube. The constant $c_n>0$ depends only on~$n$. In particular, $G$ on the cube has the same distribution as $F$ on the square.
\end{lemma}

\begin{proof}
For the $i$th digits of $X$ and~$Y$ take the digits in positions $3(i+A)$ of $z_1$ and $3(i+A+B)$ of $z_2$, respectively. These selected digits are independent and fair.

Fix $k\in K$ and $s\in S$. Write $R=R_k$ and $b=2^{-3(s+B)}$. Let $Q$ be the half-open dyadic box containing~$z$ with first side length $R$ and all other side lengths $Rb$. Its defining prefixes fix precisely the first $k$ digits of $X$ and the first $k+s$ digits of~$Y$. If $z_1$ lies in the left half of the first side, let $Q^\star$ be the rightmost quarter of $Q$ in this coordinate. Otherwise take the leftmost quarter. We have
\begin{equation}\label{quarter}
  \frac{1}{|Q|}\int_Q G=P_{k,k+s}F(X(z),Y(z)),\qquad
  \int_{Q^\star}G=\frac14\int_QG\,.
\end{equation}
Indeed, specifying either end quarter fixes only the two additional digits in positions $3(k+A)+1$ and $3(k+A)+2$ of $z_1$, both unused by~$G$.

For $z'\in Q^\star$ the vector $w=z-z'$ satisfies
\begin{equation*}
  |w_1|\ge R/4,\qquad |w_\perp|\le\sqrt{n-1}\,Rb,\qquad |w|\le\sqrt n\,R\,.
\end{equation*}
Hence $w/|w|\in C_{s+B}$. In the two parametrizations $\theta=\pm(1,\xi)/\sqrt{1+|\xi|^2}$ of the hemispheres we have
\begin{equation*}
  \sigma(C_{s+B})=2\int_{|\xi|\le4\sqrt{n-1}\,b}
  (1+|\xi|^2)^{-n/2}\,d\xi\asymp_n b^{n-1}\,,
\end{equation*}
since $b\le1$. As $|Q|=R^n b^{n-1}$, it follows from~\eqref{quarter} that
\begin{equation*}
  \av^{U_{s+B}}_{2\sqrt n\,R}G(z)
  \ge \frac{|Q|}{4(2\sqrt n\,R)^n\sigma(C_{s+B})}\,P_{k,k+s}F(X(z),Y(z))
  \ge c_n P_{k,k+s}F(X(z),Y(z))\,.
\end{equation*}
The radius $2\sqrt n\,R$ depends on $k$ alone once $A$ is fixed. We may therefore sum over $s$ with weights $p_s$ and then maximize over $k$, giving~\eqref{physical}.
\end{proof}

\begin{remark}
In dimension two one can use radius $2R$ and angular density $b^{-1}\ind_{C_{s+B}}$. Its integral is $4b^{-1}\arctan(4b)\le16$. The resulting lower bound is $1/16$ times the rectangle average, since $|Q|/(4b(2R)^2)=1/16$.
\end{remark}

\subsection{A single kernel and a single function}

\begin{proof}[Proof of Theorem~\ref{main}]
For $j\ge2$ choose $\ell_j=2^{j^2}$ in Proposition~\ref{balanced}. Apply Lemma~\ref{lift} with $B=0$, taking $A$ so large that the finite set $\mathcal R_j$ of radii in~\eqref{physical} lies in $(0,2^{-j}]$. Denote the resulting equal mixture by $\Omega_j$ and the normalized indicator by $G_j=\ind_{B_j}/|B_j|$. By~\eqref{probability} and~\eqref{physical} there is a set $E_j\subset[0,1)^n$ such that
\begin{equation*}
  |[0,1)^n\setminus E_j|\le C/\ell_j,\qquad
  \max_{r\in\mathcal R_j}\av^{\Omega_j}_r G_j(z)\ge c_n\ell_j
  \quad(z\in E_j)\,.
\end{equation*}
Here and below a positive dimensional constant $c_n$ may decrease from line to line.

\paragraph{Combining the examples.}
We choose the coefficients of the kernels and the inputs separately. Put
\begin{equation}\label{assemble}
  a_j=\frac{j^4}{\ell_j},\qquad A_0=\sum_{j\ge2}a_j,\qquad
  \Omega=\frac1{A_0}\sum_{j\ge2}a_j\Omega_j,\qquad
  G=\sum_{j\ge2}j^{-2}G_j\,.
\end{equation}
Each $\Omega_j$ and each $G_j$ has integral one on its respective space. Thus both series converge in $L^1$ and almost everywhere. The kernel $\Omega$ has integral one and is axially decreasing. Indeed, all the caps have the same axis, and for $d(\theta)>0$ only finitely many distinct $C_s$ contain $\theta$. Thus the values $\Omega_j(\theta)$ are uniformly bounded in $j$ at each such point.

On $E_j$, positivity gives
\begin{equation*}
  M_\Omega G_j\ge\frac{c_n j^4}{A_0},\qquad
  \max_{r\in\mathcal R_j}\av^\Omega_r G\ge\frac{c_n j^2}{A_0}\,.
\end{equation*}
Taking $t_j=c_n j^4|B_j|/(2A_0)$ in the first estimate yields
\begin{equation*}
  \frac{t_j}{|B_j|}\,\bigl|\{M_\Omega\ind_{B_j}>t_j\}\bigr|
  \ge \frac{c_n j^4}{2A_0}|E_j|\longrightarrow\infty\,.
\end{equation*}
This proves failure of restricted weak type. For the second estimate, the complements of the $E_j$ in the cube have summable measures. By the first Borel--Cantelli lemma almost every point of the cube belongs to all but finitely many $E_j$. Since $\max\mathcal R_j\le2^{-j}$, the required infinite upper limit holds there for~$G$.

To cover $\R^n$, take
\begin{equation*}
  f(z)=\sum_{m\in\Z^n}2^{-\sum_{i=1}^n|m_i|}\,G(z-m)\,.
\end{equation*}
The coefficients are summable, so $f\in L^1(\R^n)$. On each translated cube the corresponding summand alone gives~\eqref{div} by translation invariance and positivity.

\paragraph{Angular integrability.}
Each shift in $\Omega_j$ is at most $h_{\ell_j}$. The cap measure estimate in the proof of Lemma~\ref{lift} gives $\|\Omega_j\|_\infty\lesssim_n 2^{3(n-1)h_{\ell_j}}$. Consequently,
\begin{equation*}
  \log\log(e^e+2\|\Omega_j\|_\infty)
  \lesssim_n 1+\log(1+h_{\ell_j})
  \lesssim_n \ell_j\log(\ell_j+1)\,.
\end{equation*}
For a nonnegative nondecreasing function $\Psi$, the indices with $\Omega_j<\Omega/2$ contribute at most $\Omega/2$ to the weighted mean in~\eqref{assemble}. On the other indices $\Psi(\Omega)\le\Psi(2\Omega_j)$. Thus almost everywhere
\begin{equation*}
  \Omega\Psi(\Omega)\le\frac{2}{A_0}\sum_{j\ge2}a_j\Omega_j\Psi(2\Omega_j)\,.
\end{equation*}
For $\Psi(t)=[\log\log(e^e+t)]^\gamma$, where $0\le\gamma<1$, integration gives
\begin{equation*}
  \int_{\Sph^{n-1}}\Omega\Psi(\Omega)\,d\sigma
  \lesssim_n\sum_{j\ge2}j^4\ell_j^{\gamma-1}[\log(\ell_j+1)]^\gamma<\infty\,.
\end{equation*}
The choice of $\Omega$ in~\eqref{assemble} is independent of~$\gamma$.
\end{proof}

\section{Sharp dependence on the weights}\label{weights}

The entropy in Theorem~\ref{entropy} enters in two ways. In the upper bound it is the cost of summing weak $L^1$ estimates. For the lower bound we distribute the weights over the leaves of a binary tree and choose the two success probabilities separately at each vertex.

\subsection{The upper bound}

Let $C$ be a pair of antipodal caps of angular radius $\eta\in(0,\pi/2]$ and let $U=\ind_C/\sigma(C)$. With the first coordinate along their axis, the corresponding sector of radius $r$ is contained in the box
\begin{equation*}
  [-r,r]\times[-r\sin\eta,r\sin\eta]^{n-1}\,.
\end{equation*}
The volume of this box is comparable to $r^n\sigma(C)$, uniformly in~$\eta$, since $\sigma(C)\asymp_n(\sin\eta)^{n-1}$. Thus $M_U$ is dominated by a dimensional multiple of the centered maximal operator over dilates of a fixed box. Rescaling the last $n-1$ coordinates reduces the latter to the Hardy--Littlewood maximal operator over cubes. The Jacobian appears on both sides of the weak estimate, giving $\|M_U\|_{\wt}\lesssim_n1$.

We recall the weak $L^1$ summation argument of Stein and N.~Weiss~\cite{sw}. Let $p_i>0$ with $\sum_i p_i=1$. Suppose $g_i\ge0$ satisfy $\|g_i\|_{1,\infty}\le B$, and put $h_i=p_i g_i$. For $\lambda>0$ the set on which some $h_i>\lambda$ has measure at most $\sum_i Bp_i/\lambda=B/\lambda$. At each point the terms $h_i\le p_i\lambda/2$ sum to at most $\lambda/2$. For the intermediate terms, integration of the distribution function gives
\begin{equation*}
  \int_{\{p_i\lambda/2<h_i\le\lambda\}}h_i
  \le Bp_i+\int_{p_i\lambda/2}^{\lambda}\frac{Bp_i}{t}\,dt
  =Bp_i\bigl(1+\log(2/p_i)\bigr)\,.
\end{equation*}
Outside the exceptional set, if $\sum_i h_i>\lambda$, the intermediate terms must sum to more than $\lambda/2$. Markov's inequality now yields
\begin{equation}\label{upper}
  \left\|\sum_i p_i g_i\right\|_{1,\infty}\le CB\bigl(1+\ent(p)\bigr)\,.
\end{equation}
The proof also applies to countably many terms by monotone convergence. Taking $g_i=M_{U_{s_i}}f$ and using $M_{\sum_i p_i U_{s_i}}f\le\sum_i p_i g_i$ proves the upper bound in~\eqref{entropybound}.

\paragraph{Testing on indicators.}
For completeness, we explain why passing from indicators to general inputs in~\eqref{def} preserves the best constant~\cite[Theorem~10]{ss}. Let $T_N$ be the maximum over the first $N$ positive rational radii in a fixed enumeration, and write $K_j$ for the corresponding convolution kernels. For bounded $f\ge0$ of compact support, fix $\beta>\|f\|_\infty$. In each dyadic cube $Q$ of side $2^{-m}$ choose a subset of measure $\beta^{-1}\int_Q f$. Let $g_m$ be $\beta$ times the indicator of the union of these subsets. Then $\|g_m\|_1=\|f\|_1$, and $f-g_m$ has integral zero on each cube. Subtracting the translate of $K_j$ at the center of each cube gives
\begin{equation*}
  \|K_j*(f-g_m)\|_1\le 2\|f\|_1
  \sup_{|y|\le\sqrt n\,2^{-m}}\|K_j(\cdot-y)-K_j\|_1\longrightarrow0\,.
\end{equation*}
Each $K_j$ is integrable, so translation continuity gives the limit. Thus $\|T_N f-T_N g_m\|_1\to0$ for fixed $N$. For $0<\eta<t$,
\begin{equation*}
  |\{T_N f>t\}|\le
  \frac{\|T_N f-T_N g_m\|_1}{\eta}
  +\frac{\|M_\Omega\|_{\rest}\|f\|_1}{t-\eta}\,.
\end{equation*}
Let $m\to\infty$ and then $\eta\downarrow0$. Increasing $N$ and approximating $|f|$ from below by bounded functions of compact support give the full estimate with the same constant.

\subsection{Unequal weights}

Consider a finite rooted binary tree with one leaf for each $p_i$ and two children at every internal vertex. For a vertex $w$ let $m_w$ be the total mass of the leaves in the subtree rooted at~$w$. At each internal vertex write $\alpha=m_L/m_w$ and $\beta=m_R/m_w$ for the relative masses of its children. Starting at the leaves, define
\begin{equation}\label{value}
  V_{\mathrm{leaf}}=1,\qquad V_w=\alpha V_L+\beta V_R+\alpha\beta\,.
\end{equation}
We may interchange the children, carrying their masses with them, to arrange $V_L\ge V_R$. We will choose the trial probabilities so that either strict comparison in~\eqref{gain} gives a lower bound arbitrarily close to $V_w$. The term $\alpha\beta$ in~\eqref{value} measures the gain over the weighted average of the two child values.

\begin{lemma}\label{unequal}
For every vertex $w$ and every $0<\eps<1$, there is a finite dyadic construction with the weights $p_i/m_w$ of the leaves in its subtree assigned to distinct shifts, and with a normalized indicator $F$ satisfying~\eqref{marg}, such that
\begin{equation*}
  \PP\{\D F\ge V_w-\eps\}\ge 1-\eps\,.
\end{equation*}
\end{lemma}

\begin{proof}
At a leaf use the initial construction. Suppose the assertion holds for both children of $w$. Put $V=V_w$ and define
\begin{equation*}
  q_L=\frac{\alpha(V_L+\beta)}{V},\qquad q_R=\frac{\beta V_R}{V}\,.
\end{equation*}
These numbers are positive and sum to one by~\eqref{value}. Since $V_R\le V_L$ we have $V\le V_L+\beta$, and hence
\begin{equation}\label{target}
  \beta+\frac{\alpha V_L}{q_L}
  =V+\beta\left(1-\frac{V}{V_L+\beta}\right)\ge V,\qquad
  \frac{\beta V_R}{q_R}=V\,.
\end{equation}

Choose positive dyadic $u,v$ tending to zero with $u/(u+v)\to q_R$ and $v/(u+v)\to q_L$. At each step take a common denominator $2^b$ and choose $D$ large enough that $\rho^D\to0$ along the sequence. By~\eqref{c},
\begin{equation*}
  cu=\frac{u+v-uv}{v(1-\rho^D)}\longrightarrow\frac1{q_L},\qquad
  cv=\frac{u+v-uv}{u(1-\rho^D)}\longrightarrow\frac1{q_R}\,.
\end{equation*}
Also $\PP(I=J)=\pi+\rho^D\to0$, since $\pi\le\min(u,v)$. Fix finite parameters for which this probability is at most $\eps/2$ and, by~\eqref{target},
\begin{equation*}
  \min\{\beta+\alpha cu V_L,\ \beta cv V_R\}\ge V-\eps/2\,.
\end{equation*}

Apply the induction hypothesis to both children with a tolerance $\delta>0$ so small that $\delta\max\{1,\alpha cu,\beta cv\}\le\eps/2$. Combine the constructions by~\eqref{density} and~\eqref{shifts}. Conditional on the choice of a child and a copy by a strict comparison, that copy fails its estimate with probability at most~$\delta$. Otherwise~\eqref{gain} gives $\D F\ge V-\eps$. The total exceptional probability is at most $\eps/2+\delta\le\eps$, and Lemma~\ref{marglemma} gives the assertion about~$F$.
\end{proof}

\subsection{Choosing the tree}

\begin{proof}[Completion of the proof of Theorem~\ref{entropy}]
At any internal vertex where one leaf carries more than $2/3$ of the relative mass, make that leaf one child and group the remaining leaves into the other. Call this split unbalanced. Otherwise split the leaves into two groups of relative masses in $[1/3,2/3]$. Indeed, a leaf in this range can form a group by itself. If all masses are smaller than $1/3$, add them until the total first reaches $1/3$, at which time it is less than $2/3$.

The unbalanced vertices satisfy $\sum_{w\ \mathrm{unbalanced}}m_w\le3/2$, because $m_w$ is at most $3/2$ times the mass of the isolated leaf and these leaves are distinct. Put $h(t)=-t\log t-(1-t)\log(1-t)$. Summing over all internal vertices gives
\begin{equation*}
  \ent(p)=\sum_w m_w h(\alpha_w),\qquad
  V_{\mathrm{root}}=1+\sum_w m_w\alpha_w\beta_w\,.
\end{equation*}
For the first identity, the product of the relative masses along the path to leaf $i$ is $p_i$. Expand $\log(1/p_i)$ along this path and sum with weights $p_i$. For the second identity multiply~\eqref{value} by $m_w$ and telescope. Since $h(t)\le\log 2$ and $\alpha_w\beta_w\ge2/9$ at each balanced split,
\begin{equation}\label{treebound}
  \ent(p)\le(\log 2)\left(\frac32+\frac92(V_{\mathrm{root}}-1)\right)\,.
\end{equation}

Apply Lemma~\ref{unequal} at the root with $\eps=1/4$, followed by Lemma~\ref{lift}. For the resulting placement and a normalized indicator $G$ we have
\begin{equation*}
  M_{\Omega_{p,B}} G\ge c_n(V_{\mathrm{root}}-1/4)
  \quad\text{on a set of measure at least }3/4\,.
\end{equation*}
Testing at half this level gives $\|M_{\Omega_{p,B}}\|_{\rest}\ge(3c_n/8)(V_{\mathrm{root}}-1/4)$. As $V_{\mathrm{root}}\ge1$, this proves the lower bound in~\eqref{entropybound} by~\eqref{treebound}. The bound holds for the chosen shifts translated by any common integer $B\ge0$.

Finally suppose $\ent(p)=\infty$. Partition the indices into consecutive finite blocks $I_j$ with entropy sums at least $4^j$. For $m_j=\sum_{i\in I_j}p_i$ and $p^{(j)}=(p_i/m_j)_{i\in I_j}$ we have
\begin{equation*}
  m_j\ent(p^{(j)})=\sum_{i\in I_j}p_i\log(1/p_i)+m_j\log m_j
  \ge 4^j-1/e\,.
\end{equation*}
Apply the finite construction to each $p^{(j)}$, using the translation $B$ to place its shifts beyond all previous ones. The full kernel dominates each normalized block kernel multiplied by $m_j$. Its restricted weak constant is therefore at least $c_n(4^j-1/e)$ for every~$j$.
\end{proof}

\section{The iterated logarithm for axially decreasing kernels}\label{orlicz}

For an axially decreasing kernel, the mass in each angular annulus controls the values in the next larger annulus. We use this observation to deduce the positive endpoint from Fefferman's entropy condition~\cite{fefferman}.

\begin{proposition}\label{axial}
If $\Omega\ge0$ is axially decreasing and
\begin{equation*}
  \int_{\Sph^{n-1}}\Omega\log\log(e^e+\Omega)\,d\sigma<\infty\,,
\end{equation*}
then $M_\Omega$ is of weak type $(1,1)$.
\end{proposition}

\begin{proof}
For $j\ge0$ let
\begin{equation*}
  A_j=\{\theta:d(\theta)\le2^{-j}\},\qquad B_j=A_j\setminus A_{j+1},\qquad
  m_j=\int_{B_j}\Omega\,d\sigma\,.
\end{equation*}
Both $\sigma(A_j)$ and $\sigma(B_j)$ are comparable to $2^{-j(n-1)}$. On $B_j$ the kernel is bounded almost everywhere by its mean on $B_{j+1}$, and outside $A_0$ by its mean on~$B_0$. Consequently, up to a null set,
\begin{equation*}
  \Omega\le\frac{m_0}{\sigma(B_0)}+\sum_{j\ge0}c_j\frac{\ind_{A_j}}{\sigma(A_j)},
  \qquad c_j=\frac{\sigma(A_j)}{\sigma(B_{j+1})}m_{j+1}\lesssim_n m_{j+1}\,.
\end{equation*}

We claim that $\sum_{j\ge0}m_j\log(j+2)<\infty$. On the part of $B_j$ where $\Omega<2^{j(n-1)/2}$, the contribution to this sum is at most $C_n 2^{-j(n-1)/2}\log(j+2)$. On the remaining part we have $\log(j+2)\lesssim_n\log\log(e^e+\Omega)$, so the claim follows by integration over the disjoint annuli.

If $\sum_j c_j=0$, the constant term alone suffices. Otherwise put $p_j=c_j/\sum_i c_i$ and omit zero weights. Then $\sum_j p_j\log(j+2)<\infty$. For $q_j=C(j+2)^{-2}$ with $\sum_{j\ge0}q_j=1$, we have
\begin{equation*}
  p_j\log(1/p_j)=p_j\log(1/q_j)+p_j\log(q_j/p_j)
  \le p_j\log(1/q_j)+q_j\,.
\end{equation*}
Summation gives $\ent(p)<\infty$. The single-cap estimate and~\eqref{upper} now bound the cap sum, and the constant term gives a multiple of the Hardy--Littlewood maximal operator.
\end{proof}

Together with Theorem~\ref{main}, Proposition~\ref{axial} shows that $\gamma=1$ is the sharp threshold for the sufficiency of $L(\log\log L)^\gamma$ within the axially decreasing class.

\section{A finite family of rays}\label{rays}

The same dependence on the weights occurs for planar averages along individual rays. A line segment samples only one parameter. To recover averages over rectangles, we choose the slopes so that the two coordinates vary at alternating, widely separated binary frequencies.

For a probability vector $p=(p_1,\ldots,p_N)$ with positive entries and directions $\theta_i\in\Sph^1$, define
\begin{equation*}
  \mathcal R_p f(z)=\sup_{r>0}\sum_{i=1}^N\frac{p_i}{r^2}
  \int_0^r |f(z-t\theta_i)|\,t\,dt\,.
\end{equation*}
The radius is common to all the rays. For $f\in L^1(\R^2)$, Fubini's theorem along lines in each of the finitely many directions makes these averages well defined almost everywhere.

\begin{proposition}\label{raysresult}
For every such $p$,
\begin{equation*}
  \sup_{(\theta_i)}\|\mathcal R_p\|_{\rest}
  \asymp\sup_{(\theta_i)}\|\mathcal R_p\|_{\wt}
  \asymp 1+\ent(p)\,.
\end{equation*}
The lower bound holds with distinct directions in any prescribed nonempty open arc.
\end{proposition}

\begin{proof}
Since $t/r^2\le1/r$ on $[0,r]$, each individual maximal operator is dominated by a one-sided Hardy--Littlewood maximal operator along lines. Fubini's theorem and~\eqref{upper} give the upper bound.

For the lower bound take the tree used in~\eqref{treebound} and apply Lemma~\ref{unequal} at the root with $\eps=1/4$. This gives a normalized indicator $F$ of width $h$ with $\D F\gtrsim1+\ent(p)$ on a set of probability at least $3/4$. Index the weights by their assigned shifts $s\in S$. Choose an integer $b$ so large that $B=2^b\ge1000(h+N+1)$, and put $L=2b$. For $z=(x,y)\in[0,1)^2$, form $X,Y$ from the digits in positions $Li$, $i\ge1$, of $x,y$, respectively. As before, $G(z)=F(X,Y)$ on the square, extended by zero, is a normalized indicator. For each shift take
\begin{equation*}
  \lambda_s=2^{-Ls-b},\qquad
  \theta_s=\frac{(1,\lambda_s)}{\sqrt{1+\lambda_s^2}}\,.
\end{equation*}

\paragraph{Keeping the prescribed prefixes.}
On the set $\{\D F\ge V_{\mathrm{root}}-1/4\}$ of probability at least $3/4$, let $k$ be the least maximizing index in~\eqref{D}. It depends only on $X,Y$. Put $R=2^{-Lk}$. Require the digit of $x$ in position $Lk+1$ to be one. For every $s\in S$, require also that the first $b$ digits of $y$ after position $L(k+s)$ are not all zero. Conditional on $X,Y$, all these requirements involve unused digits. By a union bound they hold simultaneously with probability at least $1/2-N/B$. This leaves a set of area at least $(3/4)(1/2-N/B)$.

At each remaining point the distances to the left endpoints of the two dyadic intervals of lengths $R$ and $R2^{-Ls}$ are at least $R/2$ and $R2^{-Ls}/B$, respectively. Thus for $1/8\le t\le1/4$,
\begin{equation*}
  (x-Rt,\ y-\lambda_s Rt)
\end{equation*}
stays in the same rectangle as $(x,y)$. In particular the first $k$ selected digits of $x$ and the first $k+s$ selected digits of $y$ are unchanged.

\paragraph{Sampling the remaining digits.}
Fix $s$ and prescribe any pattern for the remaining selected digits through depth~$h$. The digit in position $j$ of $\xi\in[0,1)$ is the parity of $\lfloor2^j\xi\rfloor$. As $t$ varies, a prescribed digit therefore imposes a translated half-period condition. For $m\ge1$, the digits in positions $L(k+s+m)$ of the second coordinate and $L(k+m)$ of the first have respective frequencies
\begin{equation*}
  2^{Lm-b-1}=\frac{B^{2m-1}}2,\qquad
  2^{Lm-1}=\frac{B^{2m}}2\,.
\end{equation*}
Order the required digits by increasing frequency. If there are any, the smallest frequency is at least $B/2$ and successive frequencies have ratio at least $B$.

Start with $[1/8,1/4]$. At frequency $\nu$ divide the line into periods starting at the beginning of a favorable half-period. In each current interval of length $a$, keep the first half of each complete period, ignoring endpoints. The complete periods cover length at least $a-2/\nu$. We thus retain length at least $a/2-1/\nu$. Relative to $a/2$ the loss is at most $2/(a\nu)$. Initially $a=1/8$, and at every later step $a=1/(2\nu_{\mathrm{prev}})$, so this loss is at most $32/B$ throughout. Each pattern of $d\le2h$ digits consequently occurs on a set of length at least
\begin{equation*}
  \frac{2^{-d}}8(1-32/B)^{2h}
  \ge\frac{2^{-d}}8(1-64h/B)\ge \frac{2^{-d}}{16}\,.
\end{equation*}
Under the dyadic conditional distribution each pattern has probability $2^{-d}$. Summing its nonnegative value of $F$ times the length just obtained gives
\begin{equation*}
  \int_{1/8}^{1/4}G(x-Rt,y-\lambda_s Rt)\,dt
  \ge\frac1{16}P_{k,k+s}F(X,Y)\,.
\end{equation*}

\paragraph{Returning to the rays.}
On this segment arclength from $z$ is $u=Rt\sqrt{1+\lambda_s^2}\le R$, so $R^{-2}u\,du=(1+\lambda_s^2)t\,dt$. Since $t\ge1/8$,
\begin{equation*}
  \frac1{R^2}\int_0^R G(z-u\theta_s)\,u\,du
  \ge\frac1{128}P_{k,k+s}F(X,Y)\,.
\end{equation*}
The same $k$ and $R$ work for every $s$. Summing with weights $p_s$ gives $\mathcal R_p G\ge\D F/128$ on a set of area bounded below by an absolute constant. This proves the restricted weak lower bound. The slopes are distinct and at most $2^{-b}$. Increasing $b$ and rotating the entire configuration places all the directions in the prescribed arc.
\end{proof}

\pdfbookmark[1]{References}{references}

\end{document}